\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdftitle={One-step experiments characterize minimax regret in interactive decision making},
 pdfauthor={Xuyang Peng}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\U}{\mathcal U}
\newcommand{\one}{\mathbf 1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\vertx}{vert}
\title{One-step experiments characterize minimax regret\\ in interactive decision making}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
An unknown model is fixed. Each decision incurs a cost and produces a fresh observation from a known experiment indexed by the model and the decision. We characterize the minimax expected cumulative cost, including regret, for finite model and decision sets and standard Borel observations. Using only one-step experiments, we assign a slope and a ceiling to each finite array of nonzero nonnegative integer rows. The upper envelope $\Phi$ of the resulting capped lines satisfies $[1-(1-1/T)^T]\Phi(T)\le R_T\le\Phi(T)$ at every horizon $T$. Both constants are sharp, even with observed rewards. The two prices come from fractional covers and the common mass of unnormalized mixtures. We prove that $\Phi(T)$ equals the minimax cost of sequential experimentation with a terminal decision priced at $T$ times its one-step cost. Random termination allows us to round the attainable costs to a finite array while preserving every information inequality, including at zero cost. We give an explicit finite cutoff and extend the characterization to arbitrary dominated model classes with finitely many decisions.
\end{abstract}

\section{Introduction}

A decision that earns little today may reveal which decisions will earn more tomorrow. How much regret must a learner incur to resolve this uncertainty? We seek a characterization using the experiments available in \emph{one} round, with the same numerical invariants working at every horizon.

Let $I$ be a model set and $A$ a decision set, both finite and nonempty for now. For each $i\in I$ and $a\in A$ we know a cost $c_{ia}\in[0,1]$ and a probability law $P_{ia}$ on a standard Borel space $Y$. The model $i$ is unknown and fixed. At round $s$ a policy chooses $A_s$ using its past decisions, observations and private randomization. Given the past and $A_s=a$, the observation has law $P_{ia}$ in model $i$. The policy is measurable and its private randomness is independent of the model and the randomness generating the observations. Our target is
\begin{equation}\label{eq:risk}
 R_T=\inf_\pi\max_{i\in I}\E_i^\pi\sum_{s=1}^T c_{iA_s},
 \qquad T\in\{1,2,\ldots\}.
\end{equation}
Only the observation is communicated to the learner. For stochastic decision making with structured observations (DMSO) \cite{FKQR}, take
$c_{ia}=\max_b f_i(b)-f_i(a)$, where $f_i(a)$ is the expected reward in $[0,1]$. The observation can include the realized reward and arbitrary side information. In an episodic problem a decision can specify an entire policy for one episode, with its trajectory as the observation.

\paragraph{A static description.}
We assign two numbers $s_V$ and $u_V$ to each finite array $V$ of nonzero nonnegative integer rows on $I$. Our result is
\begin{equation}\label{eq:main}
 \Phi(t)=\sup_V\min\{t s_V,u_V\},\qquad
 \left[1-\left(1-\frac1T\right)^T\right]\Phi(T)
 \ \le\ R_T\ \le\ \Phi(T).
\end{equation}
The price $s_V$ measures the cost of acting while uncertain. The price $u_V$ measures the cost of removing the same uncertainty. Both are computed by testing single decisions on finitely many mixtures, whose weights can be listed before the experiments and costs are given. The parameter $t>0$ enters only through the displayed minimum.

For example, fix $\Delta>0$. To certify $R_T\le T\Delta$ it suffices to show that every array has $s_V\le\Delta$ or $u_V\le T\Delta$. To certify $R_T>(1-e^{-1})T\Delta$ it suffices to find one array violating both bounds. The comparison constants are uniform even when the model and decision sets grow with $T$. Wei \cite[slides 91--92]{Wei} asks for a better characterization of minimax regret in DMSO. Equation~\eqref{eq:main} gives one for finite decision sets and, by Section~\ref{sec:infinite}, even for infinite model classes under domination. The result concerns regret at a given horizon. Inverting bounds at a single target accuracy can be sensitive to a nearly flat average regret curve.

\paragraph{Prior work.}
Foster, Kakade, Qian and Rakhlin \cite{FKQR} introduced the decision-estimation coefficient (DEC) to balance the cost of decisions against the information they provide. Foster, Golowich and Han \cite[Theorems~2.2 and 3.2]{FGH} developed the constrained DEC. In the informal comparison for observed rewards in \cite[Theorem~5 and Section~4]{CFHQRX}, the lower and upper bounds evaluate the DEC at radii of order $1/\sqrt T$ and $\sqrt{\log |I|/T}$ up to logarithmic factors. The original lower bound has a size condition and a subtractive term, and the upper bound uses an estimation oracle and regularity of the DEC. Estimating the model can cost more than the exploration lower bound predicts. Whether this cost is needed depends on the class \cite[Section~8.6]{FR}. Model-free variants use value-function estimation or additional information gains to refine the upper bound \cite{FGQRS,LWZ}.

Chen et al.\ \cite[Section~4]{CFHQRX} quantify the difficulty of finding a good decision by the reciprocal of the largest probability with which a single distribution on decisions can hit every model's set of near-optimal decisions. Their fractional covering number characterizes structured bandit learnability, with an exponential gap possible in the quantitative bounds. Their refined upper bound combines a covering number with a DEC on the convex hull of the model class \cite[Theorems~18--19 and Remarks~20--21]{CFHQRX}. We put cover weights on \emph{models}, use auxiliary integer losses as constraints, and price covers using the actual signal laws. Formula~\eqref{eq:main} uses a different invariant and leaves open the sharpness of particular DEC bounds.

A second line of work relates regret to information ratios. Lattimore and Gy\"orgy \cite{LG} obtain upper bounds through mirror descent. Lattimore \cite{L} uses a generalized information ratio to characterize asymptotic minimax regret exponents in partial monitoring. Gu, Han and Qian \cite{GHQ} analyze the evolution of information and success probability in a stochastic bandit family. Xu and Zeevi \cite{XZ} use an algorithmic information ratio to generate beliefs and bound frequentist regret. In a more general sequential setting Xu \cite[Theorem~A.8]{Xu} compares a log-penalized Bellman upper bound with a Bellman--Fano lower bound. The quantitative comparison uses admissibility of a hard prior, calibration and growth of the upper value, and depends on a ratio of information budgets.

Here the model stays fixed, and we optimize over the auxiliary loss used to measure information. For each such loss, information is the decrease in Bayes risk in the sense of DeGroot \cite{DeGroot,DKR}. As in the classical theory of partially observed control \cite{SS}, a family of cost vectors gives a concave function of the prior by taking a lower envelope.

\paragraph{Proof idea.}
Charge $T c_{ia}$ for a terminal decision, and allow the learner to conduct any bounded number of ordinary experiments beforehand. A random choice of which round of a $T$-round policy to make terminal gives precisely the factor in \eqref{eq:main}. We then identify the value of this stopping problem with $\Phi(T)$. Each array gives a lower bound by telescoping the decrease in Bayes risk. The converse requires a finite integer array satisfying all the one-step inequalities at once. A uniform approximation of a value function would leave additive errors at decisions that may be free. We introduce a small probability of having to make the current decision terminal. This increases its price only proportionally to its cost, while contracting the contribution of future costs. A common threshold before rounding uses exactly this contraction.

\section{Fractional covers and their prices}\label{sec:covers}

An array $V$ consists of a finite nonempty set of rows $v_e\in\Z_{\ge0}^{I}\setminus\{0\}$. Interpret $v_{ei}$ as the multiplicity of model $i$ in edge $e$. Define
\[
 K_V=\{x\in\R_{\ge0}^{I}: v_e\cdot x\ge1\text{ for every }e\},
 \qquad X_V=\vertx(K_V).
\]
The all-ones vector is feasible, and the recession cone is the nonnegative orthant. By the polyhedral representation theorem, $X_V$ is finite and nonempty and
$K_V=\operatorname{conv}(X_V)+\R_{\ge0}^{I}$.
Every vertex has a tight row, since otherwise one could scale it slightly in both directions. Models absent from all rows are allowed.

For $x\in X_V$ and $a\in A$ define the edge measures and the loss of common mass by
\begin{equation}\label{eq:defect}
 Q_e^{a,x}=\sum_i v_{ei}x_i P_{ia},\qquad
 d_V(a,x)=1-\int\min_e\frac{dQ_e^{a,x}}{d\nu_a}\,d\nu_a,
 \qquad \nu_a=\sum_i P_{ia}.
\end{equation}
The integral is the largest mass of a nonnegative measure dominated by every $Q_e^{a,x}$. Indeed its density can be taken to be the pointwise minimum. The smallest total mass among the $Q_e^{a,x}$ is one, so $0\le d_V(a,x)\le1$. It matters that we keep the full masses of the other rows. For instance, on a binary space the measures $(1,0)$ and $(1,1)$ have common mass one, which drops to $1/2$ if the second is normalized.

Write $c_a=(c_{ia})_{i\in I}$. The cover size and the two minimum prices are
\begin{equation}\label{eq:prices}
 \tau_V=\min_{x\in X_V}\one\cdot x,\quad
 b_V=\min_{a\in A,\,x\in X_V} c_a\cdot x,\quad
 g_V=\min_{\substack{a\in A,\,x\in X_V\\ d_V(a,x)>0}}
             \frac{c_a\cdot x}{d_V(a,x)} .
\end{equation}
Use $+\infty$ for an empty minimum. Thus $\tau_V>0$ and $0\le b_V\le g_V$. In \eqref{eq:main} we use
\[
 s_V=b_V/\tau_V,\qquad u_V=g_V/\tau_V.
\]
In particular $s_V\le1$. For $N\ge1$ let $\Phi_N(t)$ restrict the supremum to arrays with entries at most $N$. It is a finite maximum over subsets of a box.

\begin{theorem}\label{thm:main}
For finite $I,A$ the bounds in \eqref{eq:main} hold for every positive integer $T$. Each bound is attained with positive regret for every $T$, even when rewards are observed. For every positive integer $N$ and $0<q\le1$,
\begin{equation}\label{eq:cut}
 \Phi_N(T)\le\Phi(T)\le
 (1+(T-1)q)\Phi_N(T)+\frac{1+(T-1)q}{Nq^2}.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:cut}
Let $r=R_1=\min_{\mu\in\Delta(A)}\max_i\sum_a\mu_a c_{ia}$. If $r>0$, then
\[
 N=\left\lceil 4T^2/r\right\rceil
 \quad\Longrightarrow\quad
 [1-(1-1/T)^T]\Phi_N(T)\le R_T\le 4\Phi_N(T).
\]
If $r=0$, both $R_T$ and $\Phi(T)$ vanish.
\end{corollary}
\begin{proof}
Set $q=1/T$ in \eqref{eq:cut}. The additive term is at most $r/2\le R_T/2$ by restriction to the first round. Now use \eqref{eq:main}. If $r=0$, every action in the support of a minimizing distribution is free in every model, so $R_T=0$ and all $b_V$ vanish.
\end{proof}

For finite rational tables, including a finite signal alphabet, the cutoff requires only rational operations and comparisons. One can solve the one-round matrix game, enumerate vertices of rational polyhedra and evaluate the integral as
$\sum_y\min_e\sum_i v_{ei}x_iP_{ia}(\{y\})$.
Even after removing duplicate rows there are $2^{(N+1)^{|I|}-1}-1$ arrays in the box.

\section{A terminal decision priced at the horizon}\label{sec:stop}

Before seeing the next signal, the learner may either conduct an experiment $a$ at cost $c_{ia}$ and observe its outcome, or select a terminal decision $a$ at cost $T c_{ia}$ and stop. Let $\sigma$ be the index of the terminal decision, so there are $\sigma-1$ experiments. We require a finite deterministic bound on $\sigma$ for each rule, with no common bound over the rules. Define
\[
 S_T=\inf_\pi\max_{i\in I}\E_i^\pi
  \left[\sum_{s<\sigma}c_{iA_s}+T c_{iA_\sigma}\right].
\]
The terminal price stays the same however many experiments have been made. This feature allows us to test a single information inequality at every step.

\begin{proposition}\label{prop:stop}
With $\alpha_T=1-(1-1/T)^T$,
\[
 \alpha_T S_T\le R_T\le S_T .
\]
\end{proposition}
\begin{proof}
Run a stopping rule for at most $T$ rounds. If it stops by round $T$, repeat its terminal decision from that round onward. There are at most $T$ such repetitions including the terminal decision itself. If it has yet to stop, discarding its later costs only helps. This proves the upper bound.

Conversely, take a $T$-round policy and choose $\sigma$ independently of the entire play. Follow the policy up to decision $\sigma$ and make that decision terminal. The coefficient of the original expected cost at round $s$ is
$\Pr(\sigma>s)+T\Pr(\sigma=s)$.
To equalize these coefficients choose the probabilities in reverse geometric order. With $\beta=1-1/T$, put
\[
 \Pr(\sigma=s)=\frac{\beta^{T-s}}{T\alpha_T},
 \qquad 1\le s\le T
\]
with probability one at $s=1$ if $T=1$. They sum to one, and the coefficient at round $s$ is
\[
 \frac{1-\beta^{T-s}}{\alpha_T}+
 \frac{\beta^{T-s}}{\alpha_T}=\frac1{\alpha_T}.
\]
The comparison holds simultaneously in every model. Taking the infimum proves the claim.
\end{proof}

The central identity is
\begin{equation}\label{eq:stop}
 S_T=\Phi(T).
\end{equation}
We prove the two inequalities separately. The stopping problem will disappear from the formula, leaving just the two prices in \eqref{eq:prices}.

\section{Every array gives a lower bound}\label{sec:lower}

Fix $V$ and define, for $z\in\R_{\ge0}^{I}$,
\[
 h(z)=\min_e v_e\cdot z,\qquad
 m_a(z)=\int h\big((z_i k_{ia}(y))_{i\in I}\big)\,d\nu_a(y),
 \qquad k_{ia}=\frac{dP_{ia}}{d\nu_a}.
\]
Both functions are concave, positively homogeneous and coordinatewise nondecreasing. Think of the rows as the actions in an auxiliary decision problem, with loss $v_{ei}$ in model $i$. For a prior $p$, $h(p)$ is the minimum expected loss before the experiment. After observing the signal from $a$, the best expected loss, averaged over signals, is $m_a(p)$. Indeed, the posterior is proportional to $(p_i k_{ia}(y))_i$, and the signal density cancels the normalization by homogeneity. Where the mixture density vanishes, the integrand is zero. A measurable optimal row is obtained by breaking ties in a fixed order. In particular,
\[
 0\le m_a(z)\le h(z),\qquad
 h(x)=1,\quad m_a(x)=1-d_V(a,x)\quad (x\in X_V).
\]

\begin{lemma}\label{lem:local}
We have $\max_{p\in\Delta(I)}h(p)=1/\tau_V$. For $\lambda\ge0$, the inequalities
\begin{equation}\label{eq:local}
 \lambda h(z)\le T c_a\cdot z,\qquad
 \lambda\big(h(z)-m_a(z)\big)\le c_a\cdot z
 \quad(a\in A,\ z\ge0)
\end{equation}
hold if and only if $\lambda\le\min\{T b_V,g_V\}$.
\end{lemma}
\begin{proof}
If $h(p)>0$, then $p/h(p)$ is a cover. Thus $h(p)\le1/\tau_V$, with equality at a normalized minimum-size vertex. Testing \eqref{eq:local} at vertices gives the necessary bounds on $\lambda$.

For sufficiency the case $h(z)=0$ is immediate. Otherwise write
\[
 \frac{z}{h(z)}=\sum_j \theta_j x^j+w,\qquad
 x^j\in X_V,\quad \theta_j\ge0,\quad \sum_j\theta_j=1,\quad w\ge0.
\]
The price $c_a\cdot(z/h(z))$ is at least $b_V$. For the second inequality use monotonicity and concavity to obtain
\[
 \lambda\big(1-m_a(z/h(z))\big)
 \le \sum_j\theta_j\lambda d_V(a,x^j)
 \le \sum_j\theta_j c_a\cdot x^j
 \le c_a\cdot(z/h(z)).
\]
The middle inequality also holds at zero defect, without division. Multiplying by $h(z)$ gives \eqref{eq:local}.
\end{proof}

\begin{proposition}\label{prop:lb}
For every $T$, $\Phi(T)\le S_T$.
\end{proposition}
\begin{proof}
Take $\lambda=\min\{T b_V,g_V\}$ and a prior maximizing $h$. Expose all private coins at the start and let $p_s$ be the posterior just before decision $s$, so that the decision and its terminal status are measurable given the current information. The initial posterior is the chosen prior. At an experiment the second inequality of \eqref{eq:local} bounds the conditional expected drop in $\lambda h(p_s)$ by the conditional expected cost. At termination set the potential to zero. The first inequality then gives exactly the required bound on the final drop. Summing to the deterministic bound on $\sigma$, with zero cost and potential after termination, proves that the prior expected cost is at least $\lambda/\tau_V$. Take the worst model, the infimum over rules and finally the supremum over arrays.
\end{proof}

\section{A finite array for every hard problem}\label{sec:upper}

We need a converse to Proposition~\ref{prop:lb} that works even for a continuum of signals. We will round a set of attainable cost vectors. The crucial property is closure under taking one experiment and then selecting a continuation from the set. For the rounded vectors we need the resulting inequality in \emph{all} coordinates at once.

\subsection{Creating room for rounding}

Fix $0<q\le1$ and write
\[
 L=1+(T-1)q,\qquad B=L/q=T-1+1/q .
\]
Restrict the stopping rules as follows. A rule can stop voluntarily at any decision. If it proposes an experiment $a$, toss a fresh coin after $a$ has been chosen. With probability $q$ make $a$ terminal instead. Otherwise conduct the experiment and continue. Keep the requirement of a finite deterministic bound, for example by insisting on voluntary termination at a prescribed last step. Let $\U$ be the set of vectors of expected costs of these rules, with one coordinate per model.

Every such rule is admissible in the original stopping problem. A terminal decision $a$ gives $T c_a\in\U$. Each coordinate of every $u\in\U$ is at most $B$, since the expected number of experiments before termination is at most $(1-q)/q$. For fixed representatives of $u^1,\ldots,u^k\in\U$, a decision $a$ and a measurable $j:Y\to\{1,\ldots,k\}$, we can realize $u'\in\U$ with
\begin{equation}\label{eq:prefix}
 u'_i=L c_{ia}+(1-q)\int u_i^{j(y)}\,dP_{ia}(y)
 \qquad(i\in I).
\end{equation}
Propose $a$ and on continuation use the rule indexed by the signal, with fresh randomness. The coefficient on the current cost is $qT+1-q=L$. The new bound on the length is one plus the maximum of finitely many bounds. In particular the procedure charges nothing extra in models where $a$ is free.

\subsection{Rounding with a threshold}

Set $\delta=B/N$ and $\eta=\delta/q$. Apply the following map coordinatewise on $[0,B]$,
\[
 D(z)=\delta\left\lceil\frac{(z-\eta)_+}{\delta}\right\rceil .
\]
Its values are in $\{0,\delta,\ldots,N\delta\}$. Since $\delta\le\eta$,
\begin{equation}\label{eq:round}
 z-\eta\le D(z)\le z,\qquad
 D(z)>0\ \Longrightarrow\ D(z)\le z-\eta+\delta.
\end{equation}
List the distinct vectors of $D(\U)$ as $w^1,\ldots,w^k$ and choose representatives $u^j\in\U$ with $D(u^j)=w^j$.

\begin{lemma}\label{lem:row}
For every $a$ and measurable selection $j(y)$ there is an index $j'$ such that
\begin{equation}\label{eq:row}
 w^{j'}_i\le L c_{ia}+(1-q)\int w_i^{j(y)}\,dP_{ia}(y)
 \qquad\text{for every }i.
\end{equation}
\end{lemma}
\begin{proof}
Use \eqref{eq:prefix} for the chosen representatives and let $w^{j'}=D(u')$. If $w^{j'}_i>0$, then
\begin{align*}
 w^{j'}_i
 &\le u'_i-\eta+\delta\\
 &\le L c_{ia}+(1-q)\int (w_i^{j(y)}+\eta)\,dP_{ia}(y)-\eta+\delta\\
 &= L c_{ia}+(1-q)\int w_i^{j(y)}\,dP_{ia}(y).
\end{align*}
Here $q\eta=\delta$ cancels the rounding error. If $w^{j'}_i=0$, nonnegativity gives the same inequality. In both cases $j'$ is the index of the same rounded vector.
\end{proof}

\subsection{Extracting the cover}

The finite minimax theorem gives
\begin{equation}\label{eq:game}
 W:=\max_{p\in\Delta(I)}\min_j p\cdot w^j
   =\min_{\theta\in\Delta(\{1,\ldots,k\})}\max_i
               \sum_j\theta_j w^j_i
   \ge S_T-\eta .
\end{equation}
Indeed, the same mixture of the representatives is an admissible stopping rule, and rounding decreased every coordinate by at most $\eta$. This argument uses only a finite game, regardless of the cardinality of $\U$.

Suppose $S_T>\eta$, as otherwise $S_T\le L\Phi_N(T)+\eta$ already. Then $W>0$, so no $w^j$ is zero. Use the integer rows $v_j=w^j/\delta$ to form $V$. By Lemma~\ref{lem:local}, $W=\delta/\tau_V$. Each $a$ gives the row $D(T c_a)$ in the rounded list, and hence for every $x\in X_V$,
\[
 \delta=\min_j x\cdot w^j\le x\cdot D(T c_a)\le T c_a\cdot x.
\]
Thus $T b_V\ge\delta$.

To bound $g_V$, fix $x\in X_V$ and $a\in A$. At each $y$ choose a minimizing row for $\sum_i x_i k_{ia}(y) w_i^j$. The selection is measurable, and Lemma~\ref{lem:row} gives
\begin{align*}
 \delta\le x\cdot w^{j'}
 &\le L c_a\cdot x+
    (1-q)\int\min_j\sum_i x_i k_{ia}(y)w_i^j\,d\nu_a(y)\\
 &= L c_a\cdot x+(1-q)\delta(1-d_V(a,x)).
\end{align*}
Consequently $L c_a\cdot x\ge\delta[q+(1-q)d_V(a,x)]\ge\delta d_V(a,x)$, so $g_V\ge\delta/L$. Together the two price bounds yield
\[
 L\Phi_N(T)\ge \frac{\delta}{\tau_V}=W\ge S_T-\eta .
\]
We have proved, including the discarded case,
\begin{equation}\label{eq:unif}
 \Phi_N(T)\le\Phi(T)\le S_T
 \le L\Phi_N(T)+\frac{L}{Nq^2}.
\end{equation}
First let $N$ tend to infinity with $q$ fixed, then let $q$ decrease to zero. This proves \eqref{eq:stop}. Proposition~\ref{prop:stop} now gives \eqref{eq:main}, and \eqref{eq:unif} gives \eqref{eq:cut}. It remains to verify sharpness.

\section{Sharpness and a many-model example}\label{sec:examples}

\subsection{Sharpness with observed rewards}

There are two models. A decision guesses the model. Independently in each round a public coin succeeds with probability $\rho\in(0,1]$. On success the model is revealed and the learner earns one for a correct guess and zero otherwise. On failure the signal is an erasure and the reward is zero. Thus the cost of a wrong guess is $\rho$ in expected regret. Guessing uniformly up to the first revelation, and using a uniform prior for the reverse inequality, gives
\[
 R_T=\frac{\rho}{2}\sum_{s=0}^{T-1}(1-\rho)^s
     =\frac{1-(1-\rho)^T}{2}.
\]
Take the two unit rows. The only vertex is $(1,1)$, with $\tau_V=2$, $b_V=\rho$ and defect $\rho$ for either decision. Its contribution to $\Phi(T)$ is $\min\{T\rho,1\}/2$. With $\rho=1/T$ this gives $\Phi(T)\ge1/2$ and $R_T=\alpha_T/2$. The lower bound forces equality. With $\rho=1$ a stopping rule can guess uniformly once, learn the model and then stop with a correct guess. Thus $\Phi(T)=S_T\le1/2=R_T$. This proves both sharpness assertions of Theorem~\ref{thm:main}.

\subsection{A logarithmic cost invisible on pairs}

Let the model be an unknown word in $\{0,1\}^m$, $m\ge1$. A query costs one and returns a chosen bit. A guess of the whole word costs one if incorrect and zero otherwise, and gives no feedback. On every two-model restriction one query suffices to distinguish the models, so $\Phi(T)\le1$ there. On all $n=2^m$ models we show that
\begin{equation}\label{eq:bits}
 R_T=\Phi(T)=m\qquad(T\ge m+1).
\end{equation}
Querying all bits and then stopping proves the upper bound.

For the reverse bound set $M=m+1$ and take as rows all vectors $\ell\in\{0,\ldots,M\}^{I}$ satisfying the Kraft inequality on their entries below $M$,
\[
 \sum_{i:\,\ell_i<M}2^{-\ell_i}\le1 .
\]
The exceptional value $M$ allows the row to give up on some words. For $\ell_i<M$ the integer inequality $2^{m-\ell_i}\ge 1+m-\ell_i$ holds, and at $M$ the right side vanishes. Summing shows $\sum_i\ell_i\ge nm$. The constant row $m$ is feasible, so $h$ at the uniform prior equals $m$.

We check \eqref{eq:local} with $\lambda=1$. For a guess the row with length zero on the guessed word and $M$ elsewhere proves the terminal inequality. A guess conveys no information. For a query the constant row $m$ proves the terminal inequality. Choose a minimizing row for each of the two possible outcomes, using weights $z_i$ restricted to words with that outcome. For each word take its entry in the corresponding row, add one and cap at $M$. This yields a single feasible row, since each outcome contributes at most half to the Kraft sum. Its cost against $z$ is at most $\one\cdot z+m_a(z)$, giving the information inequality. By Lemma~\ref{lem:local} this array contributes at least $m$ to $\Phi(T)$, proving the assertion for $\Phi(T)$.

To see that the regret itself equals $m$, take the uniform prior, fix the private coins and condition on the full observed history. If $K$ queries read $D$ distinct bits, the posterior is uniform on the $2^{m-D}$ compatible words. Indeed they all generate the same history, since guesses have no feedback. Each guess has conditional success probability at most $2^{D-m}$. Thus the conditional expected cost is at least
\[
 K+(T-K)(1-2^{D-m})\ \ge\ D+(T-D)(1-2^{D-m})\ \ge\ m .
\]
For the last step put $d=m-D$ and use $T-D\ge d+1$ and $2^d\ge d+1$. This proves \eqref{eq:bits}.

\section{Dominated model classes}\label{sec:infinite}

Now $I$ can be arbitrary and nonempty. Keep $A$ finite and assume that for each $a$ a probability measure dominates all $P_{ia}$, $i\in I$. Averaging these dominating measures over $a$ gives a single probability measure $\nu$ for all observations. Use suprema in place of maxima over models. For each nonempty finite $J\subseteq I$ use the previous definitions on $J$, keeping the same decisions and costs. Write
\[
 \Phi^{\rm fin}(t)=\sup_{J\subseteq I,\ 0<|J|<\infty}\Phi_J(t).
\]
Define $\Phi_N^{\rm fin}$ analogously. Thus each test involves only finitely many models.

\begin{theorem}\label{thm:dom}
Under the domination assumption,
\[
 \alpha_T\Phi^{\rm fin}(T)\le R_T\le S_T=\Phi^{\rm fin}(T).
\]
The estimate \eqref{eq:cut} holds for $\Phi^{\rm fin},\Phi_N^{\rm fin}$.
\end{theorem}

\begin{proof}
We first show that any fixed finite horizon minimax cost in our setting is the supremum of the values on finite model subsets. We give the compactness argument because the policies can use a continuum of observations.

For each decision string $a_{1:s}$ up to the horizon $H$, use a function
$w_{a_{1:s}}\in L^\infty(\nu^{s-1})$. Its value on a prescribed signal history is the probability over private coins of producing this string when supplied those signals. The empty string has weight one. The constraints are
\begin{equation}\label{eq:flow}
 0\le w_{a_{1:s}}\le1,\qquad
 \sum_{a_s}w_{a_{1:s}}(y_{1:s-1})
       =w_{a_{1:s-1}}(y_{1:s-2})
\end{equation}
almost everywhere, with the right side interpreted as one for $s=1$. Conversely, choose measurable representatives and use the ratios of child to parent weights as conditional probabilities wherever these are defined and consistent. Choose any distribution elsewhere. Induction recovers the weights almost everywhere. All model laws for each fixed decision string are absolutely continuous with respect to the corresponding product measure, so exceptional histories have no effect on cost.

These weights form a compact set in the product weak-star topology. Indeed the order intervals are weak-star closed in the unit balls, which are compact by Banach--Alaoglu. The equalities are closed as well, since ignoring the last signal is adjoint to integrating it out on $L^1$. Each model's expected cost is continuous and linear in the weights. For example the contribution of string $a_{1:s}$ to round $s$ is
\[
 c_{ia_s}\int w_{a_{1:s}}(y_{1:s-1})
       \prod_{k<s}\frac{dP_{ia_k}}{d\nu}(y_k)\,d\nu^{s-1}(y_{1:s-1}),
\]
whose multiplier of $w$ is integrable. At the supremum of the finite-subset values, the closed cost constraints for individual models have the finite intersection property, since each finite maximum attains its minimum on this compact set. Their intersection proves the assertion.

The same argument applies to the value $S_{T,H}$ with $\sigma\le H$. Use decisions marked as experiments or terminal, requiring a terminal decision at $H$ if still active. After termination pad with a fixed dummy decision of cost zero and law $\nu$. Restrictions on legal strings simply set some weights to zero. The cost at the first terminal decision has the additional factor $T$.

To pass to arbitrary bounded stopping rules we need a uniform estimate. For any such rule, choose an independent uniform index in $\{1,\ldots,H\}$. If the rule would conduct an experiment at that index, make it terminal instead. In each model the expected increase is at most
\[
 \frac{T-1}{H}\E_i\sum_{s<\sigma,\,s\le H}c_{iA_s},
\]
since later costs disappear. It follows on every finite restriction $J$ that
$S_{T,H}(J)\le(1+(T-1)/H)S_T(J)$.
Consequently
\[
 \Phi^{\rm fin}(T)\le S_T\le S_{T,H}
 =\sup_J S_{T,H}(J)
 \le (1+(T-1)/H)\Phi^{\rm fin}(T).
\]
Let $H$ tend to infinity and apply Proposition~\ref{prop:stop}, whose proof is modelwise. Finally, take suprema over $J$ in \eqref{eq:cut}.
\end{proof}

\paragraph{Why domination matters.}
Consider the signal laws consisting of the uniform distribution on $[0,1]$ and all point masses on $[0,1]$. A decision guesses which of the two types of law is present. It costs one for a mistake and zero otherwise. Only the signal is observed, independently of the decision. In any finite restriction containing both types, a single observation identifies the type almost surely by testing membership in the finite list of atoms. Hence $S_T=1/2$ on this restriction, by guessing uniformly once and then stopping correctly, and by the first-decision lower bound. Thus $\Phi^{\rm fin}(T)=1/2$.

In the full problem put prior probability $1/2$ on the uniform law and otherwise choose a point mass at a uniformly random point. Even after one signal the two types are equally likely. The first two guesses therefore cost one in expectation under this prior. After two signals their equality identifies the type almost surely. Uniform guesses for the first two rounds followed by this test give $R_T=1$ for every $T\ge2$. In particular the finite restrictions miss a genuine cost of learning.

\end{document}